\documentclass[11pt,a4paper]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{24,65,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Finite Memory and Uniform Subgame Perfection in Quitting Games},
pdfauthor={Dimitris Moustakas}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\eps}{\varepsilon}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\reg}{\mathcal R}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\begin{document}
\begin{center}
{\LARGE\bfseries Finite Memory and Uniform Subgame Perfection\\[3pt]
in Quitting Games\par}
\medskip
{\large Dimitris Moustakas\par}
\end{center}

\begin{abstract}
We characterize the action structures of finite quitting games for
which every nonnegative reward table admits approximate subgame-perfect
equilibria with a single horizon cutoff for all histories.
These are precisely the structures for which finite public memory
suffices for approximate subgame perfection under terminal payoffs.
The classification is
unchanged for discount factors close to one and, more generally,
for evaluations that give sufficiently little weight to any single date.
\end{abstract}

\section{The classification}\label{intro}

The horizon needed for approximate equilibrium in a quitting game
may depend on the history. Suppose at least three players have a
choice of actions and at least two can quit. A common cutoff is
then guaranteed for every nonnegative reward table exactly when
every player with a choice can quit and at most one has several
ways to continue.

Let $I$ be the finite set of players. Player $i$ has a nonempty finite
set $C_i$ of continue actions and a disjoint finite set $Q_i$ of quit
actions, possibly empty. At each live date the players move simultaneously,
using independent randomizations conditional on the public history.
All actions are observed. The live state pays zero. If anyone quits,
the entire action profile $a$ determines a vector $r(a)\in[0,1]^I$
paid at every subsequent date. Otherwise the game continues.
The normalization entails no loss for nonnegative rewards.

An evaluation $\theta=(\theta_t)_{t\ge1}$ is a probability
distribution on dates. After every live history $h$, start counting
dates afresh at one and apply the same weights. Write $T$ for the
date of the first quit. The terminal and weighted payoffs are
\[
 u^h(\sigma)=\E_\sigma^h\!\left[\one_{\{T<\infty\}}r(a_T)\right],
 \qquad
 u_\theta^h(\sigma)=\E_\sigma^h\!\left[
     \one_{\{T<\infty\}}r(a_T)\sum_{t>T}\theta_t\right],
\]
with both payments zero on perpetual play. Averages over $N$ dates
and discounting at factor $\beta\in(0,1)$ use the respective weights
\[
 \theta^N_t=\frac{\one_{\{t\le N\}}}{N},\qquad
 \theta^\beta_t=(1-\beta)\beta^{t-1}.
\]
Write $\|\theta\|_\infty=\sup_t\theta_t$. The largest gain from
a unilateral deviation over all subgames is
\[
 \reg_\theta(\sigma)=\sup_{h,i,\tau_i}
  \big[u_{\theta,i}^h(\tau_i,\sigma_{-i})-u_{\theta,i}^h(\sigma)\big].
\]
The supremum includes histories of probability zero and deviations
changing the entire continuation strategy. Write $\reg$ for the
same expression with terminal payoffs.

Call a player \emph{strategic} if she has at least two actions, and
write $I^*=\{i\in I:|C_i|+|Q_i|\ge2\}$. A profile uses \emph{finite
public memory} if it specifies mixed actions in finitely many public
states and updates the state after each public observation.
Deviations may still use the entire history.

Every player outside $I^*$ must always continue. Deleting and
reinserting these forced actions identifies all live histories and
preserves finite public memory and every remaining player's payoff
under every deviation. A deleted player has zero gain, so both
$\reg_\theta$ and $\reg$ are unchanged. Any reduced table extends
by assigning arbitrary rewards to the deleted players. If $I^*$ is
empty, play continues forever and all gains are zero.

\begin{samepage}
\begin{theorem}\label{main}
For a fixed action structure, the following are equivalent.
In \textup{(a)}--\textup{(d)}, for every reward table and every
$\eps>0$ there must exist a profile $\sigma$ with the stated property.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For averages there is a horizon $N_0$ such that
$\reg_{\theta^N}(\sigma)\le\eps$ for every $N\ge N_0$.
\item For discounted payoffs there is a $\beta_0\in(0,1)$ such that
$\reg_{\theta^\beta}(\sigma)\le\eps$ for every $\beta\in[\beta_0,1)$.
\item There is an $\eta>0$ such that $\reg_\theta(\sigma)\le\eps$
for every evaluation $\theta$ with $\|\theta\|_\infty\le\eta$.
\item The profile $\sigma$ uses finite public memory and is a
subgame-perfect $\eps$-equilibrium for the terminal payoff, that is,
$\reg(\sigma)\le\eps$.
\item At least one of the following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At most one player can quit.
\item $|I^*|\le2$.
\item Every strategic player can quit and at most one has several
continue actions.
\end{enumerate}
\end{enumerate}
Under \textup{(e)}, a single profile satisfies \textup{(a)}--\textup{(d)}
for the given table and error. In case \textup{(iii)} with
$I^*\ne\varnothing$, it can also absorb almost surely after every
history.

If \textup{(e)} fails and $m$ players can quit, some reward table
satisfies
\[
 \liminf_{\|\theta\|_\infty\to0}\reg_\theta(\sigma)
       \ge\frac{1}{20m}\qquad\text{for every profile }\sigma .
\]
For the same table, $\reg(\sigma)\ge1/(20m)$ for every profile
with finite public memory.
\end{theorem}
\end{samepage}

Henceforth take $I=I^*$. A player with one continue action and a
quit action is strategic.

\paragraph{Finite memory and uniformity.}
Only the weight assigned to dates up to and including $T$ is lost
on a play that absorbs. Since rewards lie in $[0,1]$, for any
profile $\sigma$ we have
\[
 0\le u_i^h(\sigma)-u_{\theta,i}^h(\sigma)
 \le \E_\sigma^h\!\left[\one_{\{T<\infty\}}
           \min\{1,T\|\theta\|_\infty\}\right].
\]
The right side tends to zero by bounded convergence as
$\|\theta\|_\infty\to0$. For a fixed history and deviation the
gain therefore converges to the terminal gain. Taking the supremum
after passing to the limit gives
$\reg(\sigma)\le\liminf_{\|\theta\|_\infty\to0}\reg_\theta(\sigma)$.
For the reverse bound, the weighted payoff of each deviation is
at most its terminal payoff, so
\[
 \reg_\theta(\sigma)\le\reg(\sigma)
             +\sup_h\|u^h(\sigma)-u_\theta^h(\sigma)\|_\infty .
\]
With finite public memory only finitely many prescribed continuations
occur. The last supremum thus tends to zero, giving
\begin{equation}\label{memorylimit}
 \lim_{\|\theta\|_\infty\to0}\reg_\theta(\sigma)=\reg(\sigma)
 \qquad\text{for every profile with finite public memory.}
\end{equation}
This argument requires no uniform convergence over deviations.

Applying \textup{(d)} at error $\eps/2$ gives \textup{(c)} at
error $\eps$ with the same profile. Since
$\|\theta^N\|_\infty=1/N$ and $\|\theta^\beta\|_\infty=1-\beta$,
\textup{(c)} implies both \textup{(a)} and \textup{(b)}.
Section~\ref{negative} proves the lower bound when \textup{(e)}
fails. It rules out each of \textup{(a)} and \textup{(b)} separately
and gives the terminal bound by \eqref{memorylimit}. It remains
to prove that \textup{(e)} implies \textup{(d)}.

If nobody can quit there is nothing to prove. With a sole potential
quitter, restrict her to quitting and repeat a Nash equilibrium of the
resulting one-stage game. Whenever she quits she faces the same draws,
so waiting cannot improve her payoff. For two players use a stationary
limiting-average $\eps/2$-equilibrium of Flesch, Thuijsman and
Vrieze~\cite{FTV}. The limiting average equals the terminal payoff
under any strategies, and a stationary profile has the same
continuation at every live history. This settles (i) and (ii).

\subsection*{Related work}

For classical quitting games, with one continue and one quit per
player, Solan and Vieille~\cite{SV} obtain cyclic subgame-perfect
$\eps$-equilibria under restrictions on the quit rewards.
Simon~\cite{Simon} relates existence to a recurrence problem.
Ashkenazi-Golan, Krasikov, Rainer and Solan~\cite{Paths,APS} study
sequential perfection through absorption paths and characterize
a subset of subgame-perfect equilibrium payoffs. Recent proofs
of approximate Nash equilibrium for classical quitting games use
Brouwer degree~\cite{Otte,QN}. With one continue action per
player and several possible exits, the periodic subgame-perfect
equilibria of~\cite[Theorem~8.1(i)]{TR} already give \textup{(d)}
here, since the payoff on perpetual play is zero.

With several continue actions the distinction between the initial
history and all histories matters. Solan and Solan~\cite{SS}
use linear complementarity to construct equilibria with public
signals. Their extension~\cite{Sun} covers positive recursive
general quitting games with one quit per player. When at least
two players have several continue actions, Solan, Solan and
Solan~\cite{JCL} use jointly controlled lotteries to obtain an
undiscounted $\eps$-equilibrium from the initial history.
For three or more players in this class, Section~\ref{negative}
gives reward tables for which neither a common horizon nor a common
discount threshold works after every history at small errors.

Every finite positive recursive game admits a subgame-perfect
$\eps/2$-equilibrium for terminal payoffs~\cite[Theorem~1]{PR}.
After each fixed history, the same profile bounds the gain from
any deviation by $\eps$ for all sufficiently long averages.
The horizon cutoff may depend on the history. For quitting games,
Theorem~\ref{main} characterizes the action structures for which
one cutoff can be guaranteed across all histories.

\paragraph{The main difficulty in (iii).}
Suppose only player 0 has several continue actions. Her action can
change the reward on another player's quit. It can also determine
which continuation is played if nobody quits. We let her influence
the lottery over continuations and bound what she can gain by doing
so, even after observing part of the lottery.

Section~\ref{negative} proves necessity. For sufficiency we first
test the actions of 0 over blocks with small quit probabilities in
Section~\ref{blocks}. Section~\ref{reduce} then separates two
cases. If the reference continue action is pure, compact viability
gives a finite cycle. In the mixed case we reduce the problem to
a matrix of degree one.
The central argument in Sections~\ref{slice} and~\ref{pricetrees}
produces a finite graph in which the successors of any one vertex
agree, to the required accuracy, on the payoff to 0. Her payoff
can change from one vertex to the next. Section~\ref{graphplay}
implements the graph using only observed actions.

\section{Two obstructions}\label{negative}

Suppose there are at least three players and $m\ge2$ of them
can quit. A player with several ways to continue can use her
action to predict who quits. We first consider a predictor who
cannot quit, then two predictors who can both quit.

\subsection*{Minimizing a deviation payoff}

Fix a profile $\sigma$. In the product topology on behavioral
profiles let $\mathcal F$ be the closure of its live continuations.
It is compact and contains every live successor of each of its
members, since taking a specified successor is continuous.
Omit the superscript for the empty history and set
\[
 V_i(\rho)=\sup_{\tau_i}u_i(\tau_i,\rho_{-i}),\qquad
 g=\sup_{\rho\in\mathcal F,i}\big[V_i(\rho)-u_i(\rho)\big].
\]
We claim that
\begin{equation}\label{closurebound}
          \liminf_{\|\theta\|_\infty\to0}\reg_\theta(\sigma)\ge g .
\end{equation}
Fix $\theta,i,\tau_i$. Truncating the weighted payoff after $k$
dates gives a continuous function of finitely many coordinates of
$\rho$, with error at most $\sum_{t>k}\theta_t$ uniformly in $\rho$.
Thus the gain from $\tau_i$ is continuous for this fixed evaluation.
The inequality
\[
 u_{\theta,i}(\tau_i,\rho_{-i})-u_{\theta,i}(\rho)
                         \le\reg_\theta(\sigma)
\]
holds at every live continuation of $\sigma$ and hence throughout
$\mathcal F$. Now keep $\rho,i,\tau_i$ fixed and let
$\|\theta\|_\infty\to0$. The left side converges to the terminal
gain by Section~\ref{intro}. Taking the supremum of these gains
proves \eqref{closurebound}.

Also $V_i$ is lower semicontinuous. It is the supremum over
deviations and finite $k$ of the continuous expected rewards on
$\{T\le k\}$, by nonnegativity.

Call a live successor \emph{supported} if it has positive probability
under the prescribed first actions.

\begin{lemma}\label{minimum}
Let $F\subseteq\mathcal F$ be nonempty, compact and closed under
supported successors. At each member suppose $i$ has a continue
mixture that keeps all its positive-probability live successors
in $F$ and earns at least $b$ conditional on an opponent quitting,
whenever this event has positive probability.
\begin{enumerate}
\item If $\min_F V_i<b$, then at every minimizer only $i$ can
quit with positive probability, and every live successor reached
with positive probability using the mixture is again a minimizer.
\item If $i$ never quits on the first date in $F$ and no member of
$F$ prescribes perpetual play almost surely, then $V_i\ge b$ on $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
At a minimizer write $v_*=\min_F V_i$ and let $q$ be the
probability of an opposing quit. Using the mixture and optimizing
separately after each live outcome gives
\[
 v_*\ge qb+\sum_{\rho'\ {\rm live}}\Pr(\rho')V_i(\rho')
       \ge qb+(1-q)v_* .
\]
If $v_*<b$, then $q=0$ and all successors of positive weight
minimize. In (ii) one can now use the prescribed continue mixture
at that minimizer. Since $q=0$, the same argument keeps every
supported successor in the minimizing set. Iteration gives
perpetual play, a contradiction.
\end{proof}

Whenever we apply (i) below we take $F=\mathcal F$ and a
full-support continue mixture. Thus the compact minimizing set
is itself closed under supported successors. Within it a second
player can use (ii) with a prediction in her prescribed support.
Actions with the same interpretation are grouped only for computing
current payoffs. The actual actions remain public.

\subsection*{A predictor who cannot quit}

Split the $m$ potential quitters into two nonempty groups. Map
the predictor's continue actions onto the groups. An actual quitter
gets one if her group was missed and zero otherwise. A potential
quitter who stayed gets $b=1-1/(4m)$. If just one group quits,
the predictor gets one for naming it and zero otherwise. If both
groups quit she gets $1/2$. All other rewards are zero. The sum
is at most $m$, since a positive reward to the predictor entails
a zero reward to some quitter.

Suppose $g<1/(8m)$. Someone can get at least $1/2$ by quitting
immediately, ruling out almost sure perpetual play anywhere in
$\mathcal F$. A fair prediction and Lemma~\ref{minimum}(ii)
give $V_{\rm pred}\ge1/2$.
If $\min_{\mathcal F}V_i<b$ for a potential quitter, then on her
minimizing set only $i$ can quit. Her group must be predicted with
positive probability, since otherwise she could get one immediately.
A supported prediction of that group therefore gives
$V_{\rm pred}\ge1$ throughout the set by the lemma.

A player in the opposite group earns at most $b$ there and can
obtain the probability assigned to $i$'s group by quitting now.
That probability is thus at most $b+g$ at every supported history.
By independence the predictor's expected payoff conditional on
a quit at each such date is at most $b+g$. Hence her prescribed
payoff is at most $b+g<1-g$, a contradiction.
All $m$ potential quitters therefore have value at least $b$.
Their prescribed payoffs and the predictor's sum to at least
$mb+1/2-(m+1)g>m$, which is impossible.

\subsection*{Two predictors who can quit}

It remains to consider $m\ge3$ with two potential quitters $Y,Z$
who each have several continue actions. Map their continue actions
onto $L,R$ and their quits onto $D$. Order the other $m-2$ potential
quitters. Write $X=Q$ if any of them quits, $X=C$ otherwise.
Table~\eqref{eq:game} gives rewards in the order $X,Y,Z$, with rows for $Y$
and columns for $Z$. The first actual quitter in the order gets
the $X$ reward. Every other player in the order gets four, including
all of them when $X=C$. Any players without quits get one.
Divide all rewards by 20.
\begin{equation}\label{eq:game}
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|ccc}
 X=C & L&R&D\\ \hline
 L&-&-&(4,8,13)\\
 R&-&-&(4,20,1)\\
 D&(4,13,8)&(4,1,20)&(4,1,1)
\end{array}
\qquad
\begin{array}{c|ccc}
 X=Q & L&R&D\\ \hline
 L&(1,12,12)&(5,12,8)&(1,11,13)\\
 R&(5,8,12)&(5,8,8)&(5,11,1)\\
 D&(1,13,11)&(5,1,11)&(1,1,1)
\end{array}
\end{equation}

For this proof multiply all payoffs, values and $g$ by 20.
Suppose $g<1/m\le1/3$ in these units. An immediate quit pays
at least one, so no member of $\mathcal F$ prescribes
perpetual play almost surely. For predictor $j$ write $p_j,s_j$
for the probabilities of $L,R$. If $\ell$ is the other predictor,
quitting now gives $V_j\ge1+12p_\ell$. An ordered player $i$
facing no other ordered quit can get at least $1+4s_j$ by quitting.

If $\min_{\mathcal F}V_i<4$ for an ordered player, staying earns
four on any opposing quit. Thus only $i$ can quit on her minimizing
set. There $s_j<3/4$ for both predictors, so each uses $L$ with
positive probability. Predicting $L$ gives each value at least 12
by Lemma~\ref{minimum}(ii). Let $p$ be the supremum of $p_j$ over
both predictors and this set. On a quit each predictor earns at
most $8+4p$ in conditional expectation, hence also in total.
Taking suprema of the immediate quit bounds gives
\[
                 g\ge\max\{12,1+12p\}-(8+4p)\ge1/3 ,
\]
where the minimum occurs at $p=11/12$. This is a contradiction.

Each predictor has a full-support mixture assigning $3/4$ to $L$
and $1/4$ to $R$ that earns eleven on every configuration of
opposing quits. If $\min_{\mathcal F}V_Y<11$, only $Y$ can quit
on her minimizing set. There $1+12p_Z<11$, so $Z$ uses $R$ with
positive probability and has value at least 20 by the lemma.
Yet any ordered player earns at most four there, so
$1+4s_Z\le4+g$ and $s_Z<5/6$. This bounds $Z$'s payoff by
$8+12(5/6)=18$, a contradiction. The same holds with $Y,Z$
interchanged.

The $m$ values sum to at least $4(m-2)+22$. When $X=Q$, the
three entries in the table sum to at most 25 and the remaining
$m-3$ ordered players each get four. When $X=C$, the two
predictors together get at most 21 and all $m-2$ ordered players
get four. In either case the total is at most $25+4(m-3)$.
The difference is one, exceeding $mg$. In normalized units the
two constructions give $g\ge1/(8m)$ and $g\ge1/(20m)$, respectively.
Equation~\eqref{closurebound} gives the stated lower bound along
every sequence of evaluations with $\|\theta\|_\infty\to0$.
These cases exhaust the failures of \textup{(e)}. If a remaining
player cannot quit, she has several continue actions. Otherwise
everyone can quit and at least two players have several continue
actions.

\section{Continuation payoffs and small quit probabilities}\label{blocks}

It remains to establish \textup{(d)} in case \textup{(iii)}.
A single player can simply take a best quit. Otherwise write
$I=\{0,1,\ldots,n\}$,
where each \emph{ordinary} player $i\ne0$ has one continue action.
If everyone has one, designate any player as 0. Put $C=C_0$.

\subsection*{The reference mixture}

Write $e=(i,b)$ for a unilateral exit using $b\in Q_i$.
Unless restricted, sums over $e$ include the exits of 0. Let
$u^e(x)$ be its reward vector when 0 uses $x\in\Delta(C)$ if
continuing. For an exit by 0 the vector is independent of $x$.
Put
\[
 h_i(x)=\max_{e=(i,b)}u_i^e(x),\qquad d=h_0(x),\qquad
 E=\{(i,b):i\ne0,\ b\in Q_i\}.
\]
The following zero-sum game controls the gain from changing
the continue action at a quit by someone else. By minimax,
\begin{equation}\label{minimax}
 v=\max_{x\in\Delta(C)}\min_{e\in E}u_0^e(x)
   =\min_{\mu\in\Delta(E)}\max_{c\in C}\sum_{e\in E}\mu_e u_0^e(c).
\end{equation}
Fix a minimizing $\mu$. If $d\ge v$, choose any pure reference
action $x^*$. If $d<v$, choose a maximizing $x^*$ in
\eqref{minimax}. Suppress $x^*$ in $h_i$ and $u^e$. Choose a
maximizing exit $e_i$ for each player, so that
$u^i:=u^{e_i}$ satisfies $u_i^i=h_i$.

\subsection*{Verifying a finite graph}

Fix a small $0<s<1/10$. Each vertex has a price
$y\in K=[-s/8,2]^I$ and prescribes a finite block of play.
On survival the public observations determine the next vertex,
of price $w$. We use lower prices $y-s\one$ and upper prices
\begin{equation}\label{allowance}
             U_i(y)=y_i+L_i(y),\qquad s/2\le L_i(y)\le s .
\end{equation}
Here $\one$ is the vector of ones. A price is a proposed
continuation payoff. The allowances $L_i$ give room for errors
when replacing proposals by actual play. For a block $B$ let $T_B$
denote its prescribed expected payoff and $B_i^*$ the supremum
for a deviating $i$, paying the specified price on survival.
A price may depend on the observations within the block.

The comparisons we need at each vertex are
\begin{equation}\label{verify}
       T_B(w-s\one)\ge y-s\one,\qquad
       B_i^*(U_i(w))\le U_i(y)\quad(i\in I).
\end{equation}
Suppose every vertex has positive prescribed probability of
absorption in its block. Let $\alpha>0$ be the least such probability
and $J$ the largest block length. From any live history, including
one inside a block, at most $J$ dates elapse before absorption or
the next vertex. Thus for $k\ge0$,
\[
       \Pr_\sigma^h(T>(k+1)J)\le(1-\alpha)^k,\qquad
       \E_\sigma^h T\le J(1+1/\alpha).
\]
In particular the bounded survival price in the iterated lower
bound has vanishing contribution. For the upper bound iterate over
any finite number of blocks, then drop the nonnegative survival
price and pass to the limit. This also covers deviations that prevent
absorption. The gain at each vertex is at most $2s$. For internal
histories we use the same survival prices and bound the gain directly.

\subsection*{Testing the continue actions}

A one-date prescription consists of quit probabilities $p_e$ and
the conditional continue mixture $x$ of 0. Write
\[
 a_i=\sum_{e=(i,b)}p_e,\quad a=\sum_i a_i,\quad
 t=\sum_{i\ne0}a_i,\quad \pi=1-\prod_i(1-a_i).
\]
Thus $\pi$ is the probability of absorption, with
$a/(n+1)\le\pi\le a$ and $\pi=a+O(a^2)$. With price $w$ on
survival let $T_p(w)$ be the one-date payoff and $P_{p,i}(w_i)$
the payoff from passing, using $x$ for 0. Uniformly for bounded
prices and uniformly over $x$,
\begin{align}
 T_p(w)&=w+\sum_e p_e(u^e(x)-w)+O(a^2),\label{expand}\\
 P_{p,i}(w_i)&=w_i+\sum_{e=(j,b),\,j\ne i}p_e(u_i^e(x)-w_i)
                 +O(a^2).\label{pass}
\end{align}
For $t>0$ put $g(c)=t^{-1}\sum_{e\in E}p_e u_0^e(c)$
and $\bar g=g(x)$, extending linearly. For $t=0$ put $g\equiv v$.
We suppress $x$ in $T_p$ and $P_{p,i}$.

The point of the next lemma is that 0 may prefer an individual
continue action to $x$. We spread the attempts across dates, so
that earning substantially more than $\bar g$ requires a detectable
change in her play.

\begin{lemma}\label{test}
Fix $0<\xi<s/8$. For sufficiently small $a>0$, suppose $w\in K$,
$w_i\ge h_i(x)-s/8$ for all $i$, and
\begin{equation}\label{assume}
     w_0\ge v-s/8\qquad\text{or}\qquad t(v-\bar g)\le\xi a/8 .
\end{equation}
There is a finite block $B$ with positive prescribed probability
of absorption such that
\begin{align}
 T_B(w-s\one)&\ge T_p(w-s\one)-\xi a\one,\label{lower}\\
 B_i^*(U_i(w))&\le P_{p,i}(U_i(w))+\xi a\qquad(i\in I).\label{upper}
\end{align}
If only $i$ is scheduled to quit and either $i=0$ or $x$ is
pure, the upper error for $i$ is zero. At every internal live
history, with the indicated survival prices, the prescribed payoff
is at least $w_i-2s$ and any deviation pays at most $w_i+2s$.
\end{lemma}

\begin{proof}
Put $\gamma=\xi/8$, $H=16/\xi$ and $z=U_0(w)$. Take $Ha<1$.
For at most $M$ dates each player uses her quit actions with
probabilities $p_e/M$ and otherwise continues. All draws are
fresh and independent across players. Conditional on continuing,
0 uses $x$. Upon survival record her action $c_k$.
Stop the schedule at the first $m\le M$ such that
\begin{equation}\label{alarm}
                \sum_{k=1}^m(g(c_k)-\bar g)>\gamma M .
\end{equation}
If this occurs and $z\ge v+\xi/4$, append one date with quit
probabilities $Ht\mu_e$ for $e\in E$ and with 0 continuing
according to $x$. Otherwise there is no extra date.

From any live history the probability of an opposing quit in the
remaining block is at most $(1+H)a$, by summing the bounds for
each date. Any strategy that always passes at upper prices therefore pays
$U_i(w)+O_\xi(a)\ge w_i+s/2-O_\xi(a)$. Quitting now pays at most
$h_i(x)+O_\xi(a)$, including on the extra date. The difference
is at least $3s/8-O_\xi(a)>0$. Thus an optimal deviation at upper
prices never quits. For 0 we still have to optimize the choice of
continue action. Under prescribed play the probability of any quit
is also at most $(1+H)a$, so the lower payoff differs from $w_i-s$
by $O_\xi(a)$. These bounds give the internal estimates even at
histories of probability zero. The first date alone gives positive
probability of absorption under prescribed play.

For the comparisons at the start of the block, consider prescribed
play or an ordinary player passing throughout. Presample the $M$
independent continue draws of 0. If $\tau$ is the first crossing
in \eqref{alarm}, capped at $M$, and $S_m$ its left-hand side,
orthogonality of the stopped increments gives
\[
  (\gamma M)^2\Pr(\text{crossing})\le\E S_\tau^2
   =\sum_{k=1}^M\E\!\left[\one_{\{\tau\ge k\}}
                           (g(c_k)-\bar g)^2\right]\le M .
\]
Conditional on a live crossing, changing the rest of the schedule
can affect the payoff only if some quit occurs in one of the two
schedules. The conditional probability is $O_\xi(a)$. Thus the
cost of the test is $O_\xi(a/M)$. We use this crossing estimate
only from the start of the block.

Without the test, summing over pairs bounds the probability of
two or more quit draws in the presampled schedule by $a^2/2$.
Each single draw of type $e$ contributes its unilateral payoff
with total weight $p_e$ up to these pair errors. Thus
\eqref{expand} and \eqref{pass} give the required comparisons
up to $O_\xi(a^2+a/M)$. If only an ordinary $i$ is scheduled and
$x$ is pure, no alarm occurs when she passes and her payoff is
exactly the upper price.

For 0 it suffices to consider a pure sequence of continue actions
on the surviving path, since all other players have a single way
to continue. Write $m=M$ if there is no crossing. At date $k\le m$
the conditional gain over $z$ from an opposing quit, weighted by
its probability, is $(t/M)(g(c_k)-z)+O((t/M)^2)$. The probability
of reaching each such date differs from one by at most $t$.
Thus up to $O_\xi(a^2)$, uniformly in $M$ and the sequence,
the scheduled contribution above $z$ is
\[
  \frac{t}{M}\sum_{k=1}^m(g(c_k)-z)
       \le \frac{mt}{M}(\bar g-z)+t(\gamma+1/M),
\]
using the overshoot of at most one. Compare this with $t(\bar g-z)$.
There are no dropped dates without a crossing. At a crossing with
$z<v+\xi/4$, the first alternative of \eqref{assume} is impossible
since it would give $z\ge v+3s/8$. Thus the excess from dropping
dates is at most $t(z-\bar g)_+\le \xi t/4+\xi a/8$.
If an extra date is used, \eqref{minimax} bounds its contribution
above $z$, even after optimization, by
\[
             Ht(v-z)+O_\xi(a^2)\le -4t+O_\xi(a^2).
\]
Here the probability of reaching that date is $1-O(a)$ and the
probability of simultaneous quits there is $O_\xi(a^2)$.
This covers the loss from dropping dates, at most $3t$.
For $t=0$ the upper payoff is exactly $z$. In all cases the excess
over \eqref{pass} is at most $\xi a/2+t/M+O_\xi(a^2)$.
Taking $a$ small and then $M$ large proves
\eqref{lower}--\eqref{upper}.
\end{proof}

\subsection*{When repeating one block suffices}

At $x^*$, \eqref{assume} holds whenever $w\ge h-s\one/8$,
by the choice of $x^*$. For now take $L_i=s$ for all $i$.
Suppose $u^i\ge h$ for some $i$. Use $w=y=u^i$. If $i=0$
or $x^*$ is pure, schedule $e_i$ with probability $a$.
Against passing, the upper comparison for every $j\ne i$ has
margin $sa$ before testing, as does the lower comparison.
The remaining comparison for $i$ is exact, even
after testing. Repeat the block of Lemma~\ref{test}.

The same conclusion holds if some exit $f$ of another player gives
$i$ at most $h_i$. Transfer probability $b=sa/20$ from $e_i$ to
$f$. Coupling the two prescriptions changes each of the comparisons
with margin $sa$ by at most $4b$. Passing now pays $i$ at most
$w_i+s-sb$, since $w_i=h_i$. Choosing $\xi<s^2/20$ gives
\eqref{verify} after testing. In both cases the gain at every
history is at most $4s$.

\section{From quit decisions to a matrix}\label{reduce}

Assume neither repetition in Section~\ref{blocks} applies.
The proof now uses the distinction between a pure and a mixed
$x^*$. A pure $x^*$ allows a cycle of deterministic continuations.
A mixed $x^*$ will also supply random draws.

\begin{itemize}
\item If $x^*$ is pure, set $S=I$. Every selected exit $e_i$
pays some other player strictly less than her threshold.
\item If $x^*$ is mixed, then $d<v$. Put
\[
 S=\{i\ne0:\ u_i^f\le h_i\text{ for some unilateral exit }f
                         \text{ by another player}\}.
\]
This set is nonempty since $e_0$ pays someone below threshold.
Every $i\in S$ pays someone below threshold at $e_i$, since
otherwise the second repetition applies. Such a player belongs
to $S$, because all ordinary exits pay 0 at least $v>d$.
\end{itemize}
Thus in either case we can fix $k(i)\in S$ for each $i\in S$
and a common $\gamma>0$ with
\begin{equation}\label{hurt}
                     u^i_{k(i)}\le h_{k(i)}-\gamma .
\end{equation}

\subsection*{Two transitions with strict payoff bounds}

From now on use the affine allowances
\[
 L_i(w)=
 \begin{cases}
 s-\lambda(1+w_{k(i)}) & i\in S,\\
 s & i\notin S,
 \end{cases}
 \qquad \lambda=s/16 .
\]
They satisfy \eqref{allowance} on $K$. When $i$ alone attempts,
she can wait through her own attempt. Conditional on survival the
price of $k(i)$ must increase to compensate for the low payoff
at $e_i$. This decreases $i$'s allowance and makes the upper
comparison strict even for her.

For a single block $w$ denotes the price after survival and $y$
the price before play. A transition $w\to y$ prepends a block to $w$.
Fix $0<\zeta<\lambda\gamma/20$ and $0<\xi<\zeta$.

\begin{lemma}\label{single}
Suppose $i\in S$, $w,y\in K$, $w\ge h-\zeta\one$,
$|w_i-h_i|\le\zeta$ and
\begin{equation}\label{near}
                   \|y-a u^i-(1-a)w\|_\infty\le\zeta a .
\end{equation}
For all sufficiently small $a>0$, the block of Lemma~\ref{test}
for $e_i$ at rate $a$ and mixture $x^*$ satisfies \eqref{verify}
with margin at least $\zeta a$ on both sides.
\end{lemma}
\begin{proof}
Before testing the lower margin is at least $(s-\zeta)a$.
For $j\ne i$ the upper margin against passing is
\[
 U_j(y)-a u^i_j-(1-a)U_j(w)
    \ge -\zeta a + aL_j(w) - \lambda\|y-w\|_\infty
    \ge (s/2-3\lambda-\zeta)a .
\]
Here $\|y-w\|_\infty\le3a$ by \eqref{near}. For $i$, passing pays
$U_i(w)$. Writing $k=k(i)$, we have
\[
 U_i(y)-U_i(w)=y_i-w_i+\lambda(w_k-y_k)
           \ge a[-2\zeta+\lambda(\gamma-2\zeta)] .
\]
Each margin exceeds $2\zeta a$, so Lemma~\ref{test} suffices.
\end{proof}

We also need transitions allowing simultaneous quits. Let $P$ be
the product of the quit simplices $\{p_i\ge0:\sum_b p_{(i,b)}\le1\}$.
For $p\in P$ choose a continuous mixture $x(p)$, equal to $x^*$
for $a\le\delta/2$, where $\delta$ is small. For $a\ge\delta$
require
\begin{equation}\label{response}
      \max_{c\in C}F_c(p)-F_{x(p)}(p)\le s\pi/8 .
\end{equation}
Here $F_c$ is the expected reward of 0 from continuing with $c$
on the event of an opposing quit, counted as zero otherwise.
Write $F_x=\sum_c x(c)F_c$.
Use weights proportional to $(F_c-\max_b F_b+\nu)_+$, with
$0<\nu<\xi\delta/(100(n+1))$, interpolating linearly from $x^*$
to these weights after normalization on $[\delta/2,\delta]$.
Only actions within $\nu$ of the maximum have positive normalized
weight. For $a\ge\delta$, \eqref{response} follows from
$\pi\ge a/(n+1)$.

When $d<v$ and $a\le\delta$, this choice gives
$t(v-\bar g)\le\xi a/8$ for sufficiently small $\delta$.
Indeed $tg(x^*)\ge tv$, and $|F_c-tg(c)|\le C_1a^2$ uniformly
in $c$. On the interpolation interval the loss in $tg$ relative
to $x^*$ is at most $\nu+2C_1a^2\le\xi a/8$, since $a\ge\delta/2$.
All smallness requirements on $\delta$ below use estimates uniform
in the mixture, so $\nu$ can be chosen after $\delta$.

For each exit $e$ let $\Delta_e(w,p)$ be the gain from that quit
over passing with price $w$, using $x(p)$ for 0 when continuing.
Define
\begin{equation}\label{output}
                   y=T_p(w)+(s/2)\pi\one\in K .
\end{equation}
Indeed $T_p(w)$ gives weight $1-\pi$ to $w$ and the remaining
weight to rewards in $[0,1]^I$. The added term reserves part of
the lower margin for the upper comparison. Choose $\delta<1/2$
small enough for Lemma~\ref{test} whenever $a\le\delta$ and its
price conditions hold.

\begin{lemma}\label{regular}
Let $w\in K$, $a>0$ and use \eqref{output}.
\begin{enumerate}
\item If $a\ge\delta$, suppose that for each player every action
in use among passing and the quits maximizes payoff, treating
$x(p)$ as 0's single passing action.
\item If $a<\delta$, it suffices that $w_i\ge h_i(x(p))-s/8$
for all $i$ and every used quit has nonnegative gain over passing.
\end{enumerate}
Then a finite block with positive prescribed probability of
absorption satisfies \eqref{verify} strictly. It is either a single
date or has the internal estimates of Lemma~\ref{test}.
\end{lemma}

\begin{proof}
The lower comparison for one date has margin $s\pi/2$.
In both cases $P_{p,i}(w_i)\le T_{p,i}(w)$. Raising the survival
price to $U_i(w)$ increases the passing payoff by at most $L_i(w)$.
As $\|y-w\|_\infty\le3\pi$, the upper margin against passing is
at least $(s/2-3\lambda)\pi$. In (i) every quit pays at most
$T_{p,i}(w)$ and \eqref{response} costs at most $s\pi/8$.
Use the date itself. In (ii) condition \eqref{assume} follows
from the mixture construction if $d<v$ and from the bound on
$w_0$ otherwise. Apply Lemma~\ref{test}. Its error $\xi a$ fits
within both margins since $\pi\ge a/2$ for small $a$.
\end{proof}

\subsection*{The pure reference action}

Write $\Pi$ for the Euclidean projection onto $P$. The equations
\begin{equation}\label{normal}
               q-\Pi q-\Delta(w,\Pi q)=0
\end{equation}
express the optimality condition in Lemma~\ref{regular}(i).
Indeed $p=\Pi q$ satisfies $p=\Pi(p+\Delta(w,p))$, which says
that each player maximizes the linear payoff against her opponents
with $x(p)$ held fixed. Conversely such a $p$ gives the unique
$q=p+\Delta(w,p)$. We use normalization, additivity, excision
and homotopy invariance of Brouwer degree~\cite{Degree}. On a
common large ball the degree at zero is one, by deforming the
bounded terms subtracted from the identity to zero.

Suppose $x^*$ is pure. At every solution with $p\ne0$, use
\eqref{output}. If $a<\delta$, everyone passes with positive
probability. The passing payoff is $w_i+O(a)$ and a best unilateral
quit gives $h_i(x(p))+O(a)$. Thus Lemma~\ref{regular} applies also
in this range by taking $\delta$ small from the outset.
If such a solution gives $y=w$, repeat its block.

Otherwise we use the successor weights proposition and compact
viability theorem of~\cite[Proposition~3.6 and Theorem~2.1]{TR}.
We state the consequence needed here. Suppose continuous equations
over a compact convex box have degree one on a common bounded
open set containing the origin,
no zeros on its boundary and continuous outputs in the box at
their zeros. Suppose the origin is a zero exactly on a nonempty
proper closed set $W$, with output the input, and no other zero
outputs its input. On $\inter_K W$ the zero at the origin must be
locally isolated uniformly for nearby inputs, with local degree
one. At each $b\in\partial_K W$ one may adjoin a continuous motion
defined for nearby inputs, starting at the identity, that moves
$b$ off itself without entering $\inter_K W$ at positive times.
Then there is a nonempty compact set $D$ such that from each
$w\in D$ some transition goes to a different $y\in D$.

For \eqref{normal} put $q_0(w)=\min\{\Delta(w,0),0\}$
componentwise. Use the translated equations
\[
  D_w(b)=b+q_0(w)-\Pi(b+q_0(w))
           -\Delta\bigl(w,\Pi(b+q_0(w))\bigr)=0 .
\]
The perturbation of $b$ is uniformly bounded, so the common-ball
degree calculation applies. The output \eqref{output} with
$p=\Pi(b+q_0(w))$ is continuous, also at $p=0$. Since $\Pi q_0=0$,
the origin is a zero precisely on $W=\{w\in K:w\ge h\}$, a
nonempty proper closed subset of $K$. Every zero with $p=0$ has
$b=0$. In the relative interior of $W$ all gains at zero are
strictly negative. For all nearby inputs and all $b$ in one small
ball the projection is zero and $D_w(b)=b$.

At $w^0\in\partial_K W$ choose $i$ with $w^0_i=h_i$. For nearby
$w$ adjoin the motion $y=(1-a)w+a u^i$ for $0\le a\le a_0$,
rescaling the interval to $[0,1]$. At $w^0$ it keeps $i$ tied
and strictly lowers the coordinate of $k(i)$ for $a>0$ by
\eqref{hurt}. Thus it leaves $w^0$ and stays outside $\inter_K W$.
For $a_0$ small, Lemma~\ref{single} applies at every positive
time throughout a neighborhood of $w^0$, since $S=I$. This verifies
the hypotheses and gives the compact set $D$.

At each $w\in D$ fix a nonconstant transition in $D$ and its block.
Keep the entire prescription fixed, including the rule at an alarm.
Changing a survival price by at most $r$ changes the payoff under
each strategy, and hence its supremum, by at most $r$. Since $U_i$
is $(1+\lambda)$-Lipschitz in the sup norm, strictness preserves
both comparisons with the same output $y$ for survival prices
in a sufficiently small ball about $w$. Use radii less than $s$
and take a finite subcover. From each center go to a center whose
ball contains its output. There is a cycle. If its centers are
$w^1,\ldots,w^k$ and their outputs $y^1,\ldots,y^k$, then $y^j$
is in the ball about $w^{j+1}$, cyclically. Play the blocks in
reverse order. Block $j+1$ now leads to block $j$, with survival
price $y^j$. Hence \eqref{verify} holds. The internal estimates
change by at most $2s$ on either side. Taking $s$ arbitrarily
small proves the pure case.

\subsection*{The mixed reference action}

Suppose now that $x^*$ is mixed. On $S$ form the matrix
\[
           A_{ji}=u^i_j-h_j,\qquad
           F_A(q)=Aq^+-q^-,\qquad q_j^\pm=\max\{\pm q_j,0\}.
\]
It has zero diagonal and each column has a negative entry.
A zero of $F_A(q)+b$ corresponds via $c=q^+$, $d'=q^-$ to
\[
        c\ge0,\quad d'=b+Ac\ge0,\quad c_jd'_j=0 .
\]
Call $A$ an $R_0$-matrix if $F_A$ vanishes only at the origin.
In that case $\deg A$ denotes the degree of $F_A$ at zero on
the open unit ball. We use the convention $F_I(q)=q$ for the
identity matrix. For the degree theory of linear complementarity
see~\cite[Chapter~6]{CPS}. In Euclidean norm, homogeneity gives
$\|F_A(q)\|\ge c_0\|q\|$ with $c_0=\min_{\|q\|=1}\|F_A(q)\|>0$.
If $\deg A=1$, translating by $b$ preserves the degree on any
ball of radius greater than $\|b\|/c_0$ centered at zero.
This yields solvability for all $b$, the $Q$-matrix property.
We will need the degree itself.

\begin{proposition}\label{lcp}
Either a single repeated block gives the required profiles at
arbitrarily small errors or $A$ is an $R_0$-matrix of degree one.
\end{proposition}
\begin{proof}
If $F_A(q)=0$ for some $q\ne0$, normalize $q^+$ to obtain
$b\in\Delta(S)$ with $Ab\ge0$ and $b_j(Ab)_j=0$. Put
$w=\sum_i b_i u^i$ with all coordinates retained. Then $w\ge h$
and $w_i=h_i$ whenever $b_i>0$. No $b_i$ equals one by
\eqref{hurt}. Schedule $p_{e_i}=a b_i$ at $x^*$, extending $b$
by zero off $S$. Use $L_i=s$ for this repetition. By
\eqref{expand}--\eqref{pass}, before testing the lower margin
at $y=w$ is $sa+O(a^2)$ and the upper margin against passing
is $sa(1-b_i)+O(a^2)$. Choosing $\xi$ small enough and then $a$
small, Lemma~\ref{test} gives \eqref{verify} for a repeated block.

Assume $A$ is $R_0$. We count solutions for which \eqref{output}
returns its input. For $p\ne0$ this fixes the price explicitly,
\begin{equation}\label{fixedprice}
                  w(p)=T_p(0)/\pi+(s/2)\one .
\end{equation}
Scaling the gains by $\pi$ removes the denominator at zero.
We also penalize quits other than the selected exits of $S$ near
zero. This singles out the coordinates of the matrix in the local
degree calculation. Let $\chi(a)=(1-2a/\delta)_+$
and define
\[
 \Psi_e(p)=\pi\Delta_e(w(p),p)
           -\chi(a)\mathbf 1_{\{e\notin\{e_i:i\in S\}\}} .
\]
Set the first term to zero at $p=0$. This gives a continuous
map since $\pi\to0$ and all prices in \eqref{fixedprice} are
bounded. The price itself need not have a limit at zero. The map
$G(q)=q-\Pi q-\Psi(\Pi q)$ again has degree one on a large ball.

\paragraph{Every nonzero prescription works.}
At a zero with $p=\Pi q\ne0$, $p$ maximizes the linear payoff
with gains $\Psi(p)$ over $P$. For $a\ge\delta/2$, the gains
are just $\Delta(w(p),p)$ multiplied by the positive scalar $\pi$.
Thus Lemma~\ref{regular}(i) applies for $a\ge\delta$. For
$\delta/2\le a<\delta$, everyone passes with positive probability,
so $\Delta_e\le0$ for every quit and $\Delta_e=0$ on used quits.
Comparing a best unilateral quit with passing gives
$w_i(p)\ge h_i(x(p))-O(a)$, as in the pure case. This gives
Lemma~\ref{regular}(ii).

For $a<\delta/2$ everyone passes with positive probability and
$x(p)=x^*$. Hence $\Psi_e\le0$, with equality on every used
quit. In particular every used quit has nonnegative actual gain.
For $i\in S$ the selected gain is nonpositive, whence
$w_i(p)\ge h_i-O(a)$.

For $i\notin S$, including 0, the penalty is the same on every
quit of $i$. Thus any quit she uses is a best quit and gives her
at least $h_i-O(a)$ on its unilateral exit. Every opponent's
unilateral exit gives her more than $h_i$, by the definition
of $S$ for ordinary players and $v>d$ for 0. Conditional on a quit,
multiple quits have probability at most $a^2/(2\pi)=O(a)$.
Equation~\eqref{fixedprice} therefore gives $w_i(p)\ge h_i-O(a)$
also off $S$. The constants here are independent of $\delta$.
Choosing it sufficiently small gives Lemma~\ref{regular}(ii).
In all cases we may repeat the resulting block.

\paragraph{The zero prescription.}
If a nonzero prescription occurs for arbitrarily small $s$, the
repetitions just constructed suffice. Otherwise fix $s$ so small
that no such prescription occurs and $s|S|/2<c_0/2$. The only
zero is $q_*=\Psi(0)$, since $\Pi\Psi(0)=0$. Its coordinates
are zero for the selected exits of $S$ and $-1$ elsewhere.

Write $q=q_*+(u,b)$ in these two groups of coordinates, using
the same ordering in the domain and range. Locally
$\Pi q=(u^+,0)$, since the simplex upper bounds are slack.
In particular $x(p)=x^*$ in this neighborhood. Hence
\[
             G(q_*+(u,b))=(H(u),\,b+K_1(u)),\qquad K_1(0)=0 .
\]
On a small product of balls the homotopy replacing $K_1$ by
$\theta K_1$, $0\le\theta\le1$, has only the zero $(0,0)$.
Indeed for any sufficiently small $u$ with $H(u)=0$ the point
$(u,-K_1(u))$ would already solve the original equations, forcing
$u=0$. The product rule now gives the local degree of $H$.

For $i\in S$ the selected gain is $h_i-w_i(p)+O(a)$, and
\[
   \pi w_i(p)=\sum_{j\in S}p_{e_j}u_i^j+(s/2)\pi+O(a^2).
\]
Since $a=\sum_j u_j^+$ and $\pi=a+O(a^2)$, subtracting the
scaled gain from $u_i-u_i^+$ gives
\begin{equation}\label{localdegree}
 H(u)= F_A(u)+(s/2)\one\one^\top u^+ + O(\|u\|^2).
\end{equation}
On a sphere of radius $r$ the difference in \eqref{localdegree}
from $F_A$ is bounded
by $(s|S|/2+C_2 r)r<c_0r$ for $r$ sufficiently small. The straight
homotopy avoids zero there. Thus the local degree is $\deg A$.
By excision it equals the large-ball degree of $G$, which is one.
\end{proof}

\section{Counting solutions on the two sides of a payoff}\label{slice}

It remains to treat the matrix in Proposition~\ref{lcp}. For $i\in S$
write $A^i$ for its column, $g_i=u^i_0$ and $D^i=(A^i,g_i)$.
At this stage retain only the surpluses $y$ over $h_S$ and the
price $z$ of 0, writing $X=(y,z)$. We now follow play forward. If $i$ alone attempts with
probability $a$, the mean price after survival must satisfy
\begin{equation}\label{forward}
           X=aD^i+(1-a)W,\qquad W=X+\frac{a}{1-a}(X-D^i).
\end{equation}
At $y_i=0$ the quitter is indifferent. We also allow a split of
$W$ into a lottery with this mean and the same last coordinate
in every outcome. This leaves 0 indifferent among the possible
continuations at the announced prices.

A function convex in $y$ cannot decrease in expectation under
such a split. The next lemma says that no such function increases
strictly in all the directions $X-D^i$ available at ties. The
following section will construct just such a function if no finite
graph of attempts and splits exists.

\begin{lemma}\label{signcount}
Suppose $A$ has entries in $[-1,1]$, zero diagonal and is
an $R_0$-matrix of degree one. Take $B=3/2$ and an interval $[l,r]$ with
$l<\min_i g_i\le\max_i g_i<r$. Put
\[
         Y=[0,B]^S,\qquad P_0=\{y\in Y:\min_i y_i=0\}.
\]
There is no $C^1$ function $\phi$ on a neighborhood of
$Y\times[l,r]$, convex in $y$ at fixed $z$, with
\begin{equation}\label{positivefield}
     \nabla_y\phi(y,z)\cdot(y-A^i)+\phi_z(y,z)(z-g_i)>0
      \qquad(y\in Y,\ y_i=0,\ z\in[l,r]).
\end{equation}
\end{lemma}

\begin{proof}
Suppose such a function exists. As $z$ increases from $l$ to $r$,
we count solutions whose exit mixture pays 0 more than $z$, with
each group of solutions weighted by its degree. At the two ends
the counts must be one and zero. We show that the way a minimum
of $\phi(\cdot,z)$ can switch between faces only allows an upward
change in the count.

By compactness we may add a small
positive multiple of $\|y\|_2^2$ to make it strictly convex in $y$.
Replace $A$ in \eqref{positivefield} by $M=A+\alpha I$ for
sufficiently small $\alpha>0$. Every entry of $M$ is less
than $B$. The same homotopy estimate on the unit sphere shows
that $M$ is $R_0$ of degree one, since
$\|F_M(q)-F_A(q)\|\le\alpha\|q\|$. Fix a common positive lower
bound $\kappa$ in \eqref{positivefield} for both $A$ and $M$.
We need the zero diagonal of $A$ for the signs of derivatives
and the positive diagonal of $M$ for a local degree.

For each $z$ minimize $\phi(\cdot,z)$ over $P_0$. The graph
$\Gamma$ of minimizers $(q,z)$ is compact by continuity and
compactness of $P_0$. Each face $y_i=0$ has a unique minimizer
by strict convexity, so the fibers are finite. If a minimizing
$q$ has two or more zero coordinates, it minimizes over $Y$.
Indeed each feasible coordinate variation remains on at least
one zero face. Thus the partial derivatives vanish at interior
coordinates, are nonnegative at zero and nonpositive at $B$.
These are the optimality conditions on $Y$. In this case $q$
is the unique minimizer on $P_0$.

If the sole zero of $q$ is $i$, the same derivative conditions
hold off $i$. Using $A_{ii}=0$ and $A_{ji}<B$ gives
\begin{equation}\label{slopesign}
 \nabla_y\phi(q,z)\cdot(q-A^i)\le0,\qquad
                   \phi_z(q,z)(z-g_i)>0 .
\end{equation}

\paragraph{Separating solutions by the payoff to 0.}
Put $R_j(q)=1-q_j/B$ and use the right-hand side
$q^\delta=q-\delta R(q)$ for $\delta>0$.
For $(q,z)\in\Gamma$ consider
\begin{equation}\label{signedlcp}
        c\ge0,\quad d'=q^\delta+Mc\ge0,\quad c_jd'_j=0 .
\end{equation}
Writing $\xi=c-d'$ gives $F_M(\xi)=-q^\delta$. The homogeneous
lower bound on $\|F_M(\xi)\|$ bounds all solutions uniformly
for $0\le\delta\le1$ and $q\in Y$. For $\delta>0$ every solution
at a minimizer has $t=\sum_j c_j>0$ since $q$ has a zero. Whenever
$t>0$, put $b=c/t$, $g(b)=\sum_j b_jg_j$
and $w=d'/(1+t)$. Then $w\in P_0$ since $w_j=0$ on the support
of $b$ and its entries are bounded above by $B$. We claim that
for all sufficiently small $\delta>0$, uniformly on $\Gamma$,
\begin{equation}\label{nogequal}
                           g(b)\ne z .
\end{equation}

At $\delta=0$ this holds for every solution of \eqref{signedlcp}
with $c\ne0$, even if $q$ is any convex combination of minimizers
at $z$. Indeed
$\phi(q,z)\le\phi(w,z)$ by convexity and minimality on $P_0$.
For $p=\nabla_y\phi(w,z)$, convexity gives
\[
 t p\cdot(w-Mb)=p\cdot(q-w)
       \le\phi(q,z)-\phi(w,z)\le0 .
\]
In fact, averaging \eqref{positivefield} for $M$ over the
support of $b$, where $w_j=0$, gives
\begin{equation}\label{weightedfield}
 p\cdot(w-Mb)+\phi_z(w,z)(z-g(b))\ge\kappa .
\end{equation}
This excludes $g(b)=z$.

If the claim fails for positive $\delta$, take a converging
sequence of minimizers and solutions with $\delta\downarrow0$
and $g(b)=z$, passing to a subsequence so that $b$ also converges.
By the preceding argument $t\to0$, so $w$ tends to the limiting
minimizer. If it has just one zero $i$, eventually $d'_j>0$
for every $j\ne i$, so $b_i=1$, contrary to \eqref{slopesign}
at the limit. Otherwise, writing $p=\nabla_y\phi(w,z)$ at each
term of the sequence, we have
\[
 p\cdot(w-Mb)=\frac{p\cdot(q-w)-\delta p\cdot R(q)}{t}
                 \le -\frac{\delta}{t}p\cdot R(q) .
\]
Here $q$ is the current minimizer.
The identity follows from $(1+t)w=q-\delta R(q)+tMb$ and the
inequality from convexity as above. At any zero coordinate $j$
of $q$ we have $\delta\le(Mc)_j\le Bt$, so $\delta/t$ stays
bounded. In the limit $p\cdot R(q)\ge0$ by the optimality
conditions on $Y$, with $R_j(q)=0$ at the upper faces. Thus the
left side has nonpositive upper limit, contradicting
\eqref{weightedfield} with $g(b)=z$. This proves \eqref{nogequal}.

\paragraph{Counting by degree.}
Fix $\delta_0>0$ such that \eqref{nogequal} holds for
$0<\delta\le\delta_0$. Take an open ball $\Omega$ centered at zero
containing all solutions in the $\xi$ variables, with room to spare.
Write
\[
  \ell_z(\xi)=\sum_i(g_i-z)\xi_i^+,\qquad
  N(q,z)=\deg\bigl(F_M+q^\delta,\,
                     \Omega\cap\{\ell_z>0\},\,0\bigr).
\]
At a zero, $\ell_z(\xi)=t(g(b)-z)$. Thus for $(q,z)\in\Gamma$
and $0<\delta\le\delta_0$ no zero lies on the separating boundary.
The total degree on $\Omega$ is one by homogeneity and $\deg M=1$.

We justify using a moving domain for $N$. At a fixed parameter
triple, enclose the two compact parts of the zero set in disjoint
open subsets of $\Omega$ with closures inside the respective strict
sign regions. The signs persist on these closures for nearby $z$.
On the compact complement in $\overline\Omega$ the norm of the
map has a positive minimum. Thus all nearby zeros are still inside
these sets, and a straight homotopy between the two nearby
right-hand sides avoids zeros on their boundaries. Excision now
computes $N$ on the same positive open set throughout the
neighborhood. Hence $N$ is locally constant on
$\Gamma\times(0,\delta_0]$ and is independent of $\delta$ by
connectedness of this interval. This uses no continuous choice
of minimizer or solution.

Suppose two distinct minimizers at $z$ have sole zeros $i$ and
$j$, necessarily distinct by uniqueness on each face.
Along the segment joining these minimizers use $\delta=0$.
There is a uniform gap between $c=0$ and all nonzero solutions.
Indeed if nonzero solutions approached zero, pass to a limit of
the corresponding points on the segment. At an interior point
all coordinates of $q$ are positive since $i\ne j$. Thus every
coordinate would eventually be inactive. At the endpoint with
sole zero $i$ only $i$ could remain active, requiring
$q_i+\alpha c_i=0$ along the sequence, impossible for $q_i\ge0$
and $c_i>0$. The same argument applies at the other endpoint.
Choose $\sigma>0$ smaller than this gap in $\|\xi^+\|$.
Restrict the positive region further to $\|\xi^+\|>\sigma$.
No zero crosses the new boundary along the segment, and
\eqref{weightedfield} with the convexity argument at $\delta=0$
excludes the separating boundary there. The degree on this
restricted region is therefore constant along the segment.
It persists at each endpoint for sufficiently small $\delta>0$.

At the endpoint with sole zero $i$, every solution with
$\|\xi^+\|\le\sigma$ must approach $c=0$ as $\delta\downarrow0$,
by compactness and the gap. Then $d'_k>0$ for $k\ne i$, so
the unique small solution has $c_i=\delta/\alpha$ and $c_k=0$
for $k\ne i$. Indeed it has strict slack off $i$ for small
$\delta$. In this orthant the derivative of $F_M$ has column
$M^i$ at $i$ and the identity columns elsewhere. Its determinant
is $\alpha>0$, giving local degree $+1$. Consequently
at a multiple minimum the contribution of the nonzero solutions
at $\delta=0$ with $g(b)>z$ is the same integer $L$ for every
minimizer, by pairwise comparison. Thus
\begin{equation}\label{crossingindex}
          N(q,z)=L+\mathbf 1_{\{g_i>z\}}
               \qquad\text{if the sole zero of $q$ is $i$}.
\end{equation}

\paragraph{The direction of a change.}
Let $N_*(z)$ be the largest of the counts at minimizers at $z$.
It is locally constant wherever these counts agree, by compactness
of $\Gamma$ and local constancy on $\Gamma$. If they disagree,
\eqref{slopesign} and \eqref{crossingindex} give strictly positive
$z$-derivative at all minimizers with count $L$, and strictly
negative derivative at those with count $L+1$. Just to the right,
only the latter neighborhoods can contain minimizers. Indeed by
compactness of $\Gamma$ every nearby minimizer lies in one of
these neighborhoods. Shrink them first so that the derivative
signs persist and the counts are constant on $\Gamma$ in each.
The value at a fixed negative-derivative minimizer goes down,
whereas every point of $P_0$ in a positive-derivative neighborhood
starts at least at the minimum and goes up. Just to the left only
the former neighborhoods can contain minimizers. Hence $N_*$
equals $L$ just to the left and $L+1$ at the tie and just to the right.
Thus $N_*$ is locally nondecreasing, hence nondecreasing on the
interval. But $N_*(l)=1$ and $N_*(r)=0$, a contradiction.
\end{proof}

\section{A finite graph of attempts and lotteries}\label{pricetrees}

\begin{proposition}\label{pricegraph}
Suppose $A$ satisfies the matrix assumptions of
Lemma~\ref{signcount} and $v\le g_i\le1$. For every
$0<\eta<1/10$ and every sufficiently small $a>0$ there is a nonempty
finite directed graph as follows.
Each vertex has a label $X=(y,z)$, an index $i\in S$ and a
probability law on its successors. With $X'$ a random successor,
\begin{align}
 &-\eta\le y_j\le2,\qquad v-\eta\le z\le1+\eta,\qquad
                   |y_i|\le\eta ,\label{graphbounds}\\
 &\|X-aD^i-(1-a)\E X'\|_\infty\le\eta a,\qquad
            \max z'-\min z'\le\eta a .\label{graphstep}
\end{align}
The extrema are over the successors of the given vertex.
The same $a$ works at every vertex. The first bound in
\eqref{graphstep} permits an error proportional to $a$ in
\eqref{forward}.
\end{proposition}

\begin{proof}
Put $\mathcal K=[-\eta,2]^S\times[v-\eta,1+\eta]$ and
\[
    \mathcal B=Y\times[v-\eta/2,1+\eta/2],\qquad
    t=a/(1-a),\qquad \rho=\eta a/8 .
\]
Use the sup norm throughout. First choose a finite set $D$ of
directions, independently of $a$, such that every $X-D^i$ for
$X\in\mathcal B$ is a convex combination of directions in $D$
within $\eta/8$ of it. Take the vertices of a rectangular grid
of mesh at most $\eta/8$ covering these vectors. Choose $a$
small enough that
\begin{equation}\label{totalshift}
                     t\sum_{d\in D}\|d\|_\infty<\eta/8 .
\end{equation}

\paragraph{A finite minimization problem.}
Subdivide each coordinate interval of $\mathcal K$ into pieces of
length at most $\rho$. Let $G$ be the resulting grid of vertices.
At $P\in G$ a move is a choice of $i$ and a law $\mu$ on $G$
satisfying \eqref{graphbounds}--\eqref{graphstep} at $P$.
For each subset of $G$ of last-coordinate spread at most $\eta a$,
laws supported \emph{within} that subset form a closed simplex.
Intersecting with the closed mean constraint and taking the finite
union over subsets and indices gives a compact set of moves.
One can always stop at cost one. A move ends play
at cost zero with probability $a$ and otherwise goes to the
successor drawn from $\mu$. Let $c:G\to[0,1]$ solve
\[
 c(P)=\min\left(\{1\}\cup
     \left\{(1-a)\sum_{Q\in G}\mu(Q)c(Q):
                     (i,\mu)\text{ is a move at }P\right\}\right).
\]
The right side is a contraction with factor $1-a$ in the sup
norm, so it has a unique fixed point. If any cost is zero, a
minimizing move there has only zero-cost successors. Taking these
moves on the set of zero-cost points gives the desired graph.

\paragraph{Lotteries over grid points.}
Suppose instead that $\beta=\min_G c>0$. For $X=(y,z)\in\mathcal K$
put
\[
 f(X)=\min_\mu\left\{\sum_{Q\in G}\mu(Q)c(Q):
        \E_\mu Q=X,\quad |Q_0-z|\le\rho
                    \text{ on the support of }\mu\right\},
\]
where $Q_0$ denotes the last coordinate. A lottery over the
corners of a cell containing $X$ is feasible. For each $Q$ the
support condition is the closed constraint
$\mu(Q)(|Q_0-z|-\rho)_+=0$. Compactness therefore gives a
minimum and lower semicontinuity of $f$. Mixing lotteries at
the same $z$ shows convexity in $y$. We have $\beta\le f\le1$.
At a grid point $P$ the degenerate lottery gives $f(P)\le c(P)$.
We do not require equality.

Fix $X=(y,z)\in\mathcal B$ with $y_i=0$. For every $d\in D$
within $\eta/8$ of $X-D^i$ and every $U$ within $\eta/4$ of
$X$, we claim
\begin{equation}\label{rankmove}
                        f(U+td)\ge(1+t)f(U).
\end{equation}
Indeed $W=U+td$ belongs to $\mathcal K$ by \eqref{totalshift}.
Take an optimal lottery for $f(W)$. Its last-coordinate spread
is at most $2\rho\le\eta a$. From every corner $P$ of a cell
containing $U$ we can use this same lottery with index $i$.
We have $|P_i|\le\eta/4+\rho<\eta$ and
\[
 \|P-aD^i-(1-a)W\|_\infty
 =\|(P-U)+a(U-D^i-d)\|_\infty
 \le \rho+3a\eta/8 <\eta a .
\]
Thus $c(P)\le(1-a)f(W)$ at each such corner. Choose corner
weights $\theta_P$ of mean $U$. Since each corner is within
$\rho$ of $U$, these weights are feasible in the definition
of $f(U)$. Hence
\[
                 f(U)\le\sum_P\theta_P c(P)\le(1-a)f(W),
\]
which is \eqref{rankmove}.

\paragraph{From differences to derivatives.}
The distance from $\mathcal B$ to the boundary of $\mathcal K$
is at least $\eta/2$. Average the translates $f(X+b)$ against
a smooth probability density supported on $\|b\|_\infty\le\eta/8$,
obtaining $F(X)$. Then average once along each of the finitely
many directions,
\[
 \phi(X)=\int_{[0,1]^D}
          F\left(X+t\sum_{d\in D}r_d d\right)\,dr .
\]
By \eqref{totalshift} the total displacement, including smoothing,
is less than $\eta/4$. Thus $\phi$ is smooth on a neighborhood of
$\mathcal B$. Each translation shifts every point of a fixed
$z$-slice by the same vector, so both averages preserve convexity
in $y$.

For $X,i,d$ as in \eqref{rankmove}, integrate first in $r_d$.
With $V=X+t\sum_{e\in D\setminus\{d\}}r_e e$, the fundamental
theorem of calculus gives
\[
 \nabla\phi(X)\cdot d
      =\int_{[0,1]^{D\setminus\{d\}}}
              \frac{F(V+td)-F(V)}{t}\,dr_{-d}\ \ge\ \beta .
\]
In fact every smoothing translate $U$ of $V$ is within $\eta/4$
of $X$, so \eqref{rankmove} bounds its difference quotient below
by $f(U)\ge\beta$. The same $\phi$ works for all $d\in D$.
Taking the convex combination representing $X-D^i$ gives
$\nabla\phi(X)\cdot(X-D^i)\ge\beta$. This contradicts
Lemma~\ref{signcount} with $l=v-\eta/2$ and $r=1+\eta/2$.
The argument uses a single fixed $a$, so it requires no lower
bound on $\beta$ as the grid is refined.
\end{proof}

\section{Implementing the lotteries}\label{graphplay}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
We are in the mixed case of Proposition~\ref{lcp} with $A$ an
$R_0$-matrix of degree one. Recall the allowances and constants
$\lambda,\gamma,\zeta,\xi$ in Section~\ref{reduce}.
Take $\eta<\zeta/8$ and choose $a<1/2$ small enough for both
Proposition~\ref{pricegraph} and Lemma~\ref{single}.

A block will consist of the indicated attempt followed, on
survival, by a lottery. We specify the lottery first to determine
the survival price for the attempt. During the lottery all players
continue for $M$ dates, with 0 drawing independently from $x^*$.
A function of the observed word selects a successor.

Put $r_*=\max_c x^*(c)<1$. Each word has probability at most
$r_*^M$. For a vertex with $k$ successors, order the words and
round each of the $k-1$ cumulative probabilities of the desired
law down to a cumulative word probability. The resulting law
differs in $\ell^1$ norm by at most $2(k-1)r_*^M$. Since the
labels have sup norm at most two and the graph is finite, one
$M$ makes the error in every mean label at most $\eta a$.
Assign every word, including those of probability zero, to a
listed successor. The draws are fresh after every attempt history.

Write $w_j=h_j+y_j$ for $j\in S$, $w_0=z$, and let $\bar w$ be
the mean successor price under the actual word probabilities.
For ordinary $j\notin S$ complete these labels by solving
\[
                        w_j=a u_j^i+(1-a)\bar w_j
\]
at all vertices. This is a contraction preserving $[h_j,1]$,
since every selected exit in $S$ gives such a player more than
$h_j$. Thus \eqref{graphbounds}--\eqref{graphstep} give
\[
 \|w-a u^i-(1-a)\bar w\|_\infty\le2\eta a,\qquad
 |w_i-h_i|\le\eta,\qquad w\ge h-\eta\one .
\]
At a vertex maximizing coordinate $j$, the first bound gives
$w_j\le a+(1-a)w_j+2\eta a$, so all coordinates are at most
$1+2\eta$. In particular $w,\bar w\in K$. Since $u_i^i=h_i$,
we also have
$|\bar w_i-h_i|\le(\eta+2\eta a)/(1-a)\le4\eta$.

We now use the attempt of Lemma~\ref{single}, with survival
price $\bar w$ and output $w$. The estimates above imply
$\bar w\ge h-\zeta\one$, $|\bar w_i-h_i|\le\zeta$ and
\eqref{near}, since $4\eta<\zeta$. Thus we have margin
$\zeta a$ in both comparisons before inserting the lottery.

The prescribed lower price at the start of the lottery is exactly
$\bar w-s\one$. For an ordinary player $j$, quitting during the
lottery pays at most $h_j$. Every successor upper price is at
least $h_j+s/2-\eta$. Hence passing is optimal at upper prices
even after a partial word. By affinity the upper value at the
start of the lottery is $U_j(\bar w)$. Player 0 can influence
the word, but $L_0=s$ since $0\notin S$. By \eqref{graphstep}
the largest successor upper price for 0 is at most
$U_0(\bar w)+\eta a$. Her quits pay at most $d$, whereas every
successor upper price is at least $v-\eta+s>d$. Even if she
could choose the successor, the increase over the upper price
used for the attempt is at most $\eta a$. This increases the
optimal value of the attempt by at most $\eta a<\zeta a$.

Thus \eqref{verify} holds for the whole block. At any partial
word, using fresh draws for the remaining letters even after an
unsupported prefix, the two bounds for an ordinary player use
the same conditional law. For 0 the spread is still at most
$\eta a$. The gain there is at most $2s+\eta a$. At any internal
attempt history Lemma~\ref{test} bounds the gain by $4s+\eta a$,
including after an alarm. All blocks, tests and words use only
finite public memory and prescribed play absorbs almost surely
after every history. Across the constructions above the terminal
gain is at most $8s$. Taking $s<\eps/16$ gives \textup{(d)}
at error $\eps/2$. By \eqref{memorylimit} the same profile
satisfies \textup{(a)}--\textup{(c)} at error $\eps$.
\end{proof}

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help develop and check arguments
and revise the manuscript.


\newpage
\begin{thebibliography}{99}
\small
\bibitem{Paths}
G.~Ashkenazi-Golan, I.~Krasikov, C.~Rainer and E.~Solan.
\href{https://doi.org/10.1007/s10107-022-01807-6}{Absorption paths and
equilibria in quitting games}. \emph{Mathematical Programming}
\textbf{203} (2024), 735--762.
\bibitem{APS}
G.~Ashkenazi-Golan, I.~Krasikov, C.~Rainer and E.~Solan.
\href{https://doi.org/10.1007/s00182-026-00982-6}{The APS approach for
undiscounted quitting games}. \emph{International Journal of Game Theory}
\textbf{55} (2026), Article 19.
\bibitem{Degree}
P.~Benevieri, M.~Furi, M.~P.~Pera and M.~Spadini.
\href{https://arxiv.org/abs/2304.06463}{An introduction to topological
degree in Euclidean spaces}. arXiv:2304.06463 (2023).
\bibitem{CPS}
R.~W.~Cottle, J.-S.~Pang and R.~E.~Stone.
\emph{The Linear Complementarity Problem}.
SIAM, 2009, \href{https://doi.org/10.1137/1.9780898719000.ch6}{Chapter~6}.
\bibitem{FTV}
J.~Flesch, F.~Thuijsman and O.~J.~Vrieze.
\href{https://doi.org/10.1287/moor.21.4.1016}{Recursive repeated games
with absorbing states}. \emph{Mathematics of Operations Research}
\textbf{21} (1996), 1016--1022.
\bibitem{QN}
D.~Moustakas.
\href{https://hexagonmath.org/2612.02177v1}{Approximate Nash equilibria
in quitting games}. Hexagon 2612.02177v1 (2026).
\bibitem{TR}
D.~Moustakas.
\href{https://hexagonmath.org/2612.02549v1}{Topological recurrence
and approximate equilibria in absorbing games}. Hexagon 2612.02549v1 (2026).
\bibitem{PR}
D.~Moustakas.
\href{https://hexagonmath.org/2612.03559v1}{Subgame perfection in
finite positive recursive games}. Hexagon 2612.03559v1 (2026).
\bibitem{Otte}
W.~M.~Otte.
\href{https://hexagonmath.org/2612.02039v1}{Periodic approximate
equilibria in $n$-player quitting games}. Hexagon 2612.02039v1 (2026).
\bibitem{Simon}
R.~S.~Simon.
\href{https://doi.org/10.1287/moor.1110.0524}{A topological approach
to quitting games}. \emph{Mathematics of Operations Research}
\textbf{37} (2012), 180--195.
\bibitem{SS}
E.~Solan and O.~N.~Solan.
\href{https://doi.org/10.1287/moor.2019.0996}{Quitting games and linear
complementarity problems}. \emph{Mathematics of Operations Research}
\textbf{45} (2020), 434--454.
\bibitem{Sun}
E.~Solan and O.~N.~Solan.
\href{https://doi.org/10.1007/s00182-021-00773-1}{Sunspot equilibrium
in positive recursive general quitting games}.
\emph{International Journal of Game Theory}
\textbf{50} (2021), 891--909.
\bibitem{JCL}
E.~Solan, O.~N.~Solan and R.~Solan.
\href{https://doi.org/10.1016/j.geb.2018.11.008}{Jointly controlled
lotteries with biased coins}. \emph{Games and Economic Behavior}
\textbf{119} (2020), 383--391.
\bibitem{SV}
E.~Solan and N.~Vieille.
\href{https://doi.org/10.1287/moor.26.2.265.10549}{Quitting games}.
\emph{Mathematics of Operations Research} \textbf{26} (2001), 265--285.
\end{thebibliography}
\end{document}